\documentclass[11pt,reqno]{amsart}

\usepackage[margin=0.90in,footskip=24pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,multirow,tabularx,longtable}
\usepackage{graphicx}
\usepackage[table]{xcolor}
\usepackage{enumitem}
\usepackage{verbatim,fancyvrb}
\usepackage{microtype}
\AddToHook{env/verbatim/begin}{\microtypesetup{protrusion=false}}
\AddToHook{env/Verbatim/begin}{\microtypesetup{protrusion=false}}
\usepackage{placeins}
\usepackage{flafter}
\usepackage{float}
\newfloat{paperbox}{htbp}{lob}
\usepackage{needspace}
\usepackage{etoolbox}
\usepackage{newunicodechar}
\newunicodechar{₀}{\ifmmode_0\else\textsubscript{0}\fi}
\newunicodechar{₁}{\ifmmode_1\else\textsubscript{1}\fi}
\newunicodechar{₂}{\ifmmode_2\else\textsubscript{2}\fi}
\newunicodechar{₃}{\ifmmode_3\else\textsubscript{3}\fi}
\newunicodechar{₄}{\ifmmode_4\else\textsubscript{4}\fi}
\newunicodechar{₅}{\ifmmode_5\else\textsubscript{5}\fi}
\newunicodechar{₆}{\ifmmode_6\else\textsubscript{6}\fi}
\newunicodechar{₇}{\ifmmode_7\else\textsubscript{7}\fi}
\newunicodechar{₈}{\ifmmode_8\else\textsubscript{8}\fi}
\newunicodechar{₉}{\ifmmode_9\else\textsubscript{9}\fi}
\newunicodechar{⁰}{\ifmmode^0\else\textsuperscript{0}\fi}
\newunicodechar{⁴}{\ifmmode^4\else\textsuperscript{4}\fi}
\newunicodechar{⁵}{\ifmmode^5\else\textsuperscript{5}\fi}
\newunicodechar{⁶}{\ifmmode^6\else\textsuperscript{6}\fi}
\newunicodechar{⁷}{\ifmmode^7\else\textsuperscript{7}\fi}
\newunicodechar{⁸}{\ifmmode^8\else\textsuperscript{8}\fi}
\newunicodechar{⁹}{\ifmmode^9\else\textsuperscript{9}\fi}
\newunicodechar{ᵃ}{\ifmmode^a\else\textsuperscript{a}\fi}
\newunicodechar{ᵇ}{\ifmmode^b\else\textsuperscript{b}\fi}
\newunicodechar{ᶜ}{\ifmmode^c\else\textsuperscript{c}\fi}
\newunicodechar{ᵈ}{\ifmmode^d\else\textsuperscript{d}\fi}
\newunicodechar{ᵉ}{\ifmmode^e\else\textsuperscript{e}\fi}
\newunicodechar{ᶠ}{\ifmmode^f\else\textsuperscript{f}\fi}
\newunicodechar{ᵍ}{\ifmmode^g\else\textsuperscript{g}\fi}
\newunicodechar{ʰ}{\ifmmode^h\else\textsuperscript{h}\fi}
\newunicodechar{ⁱ}{\ifmmode^i\else\textsuperscript{i}\fi}
\newunicodechar{ʲ}{\ifmmode^j\else\textsuperscript{j}\fi}
\newunicodechar{ᵏ}{\ifmmode^k\else\textsuperscript{k}\fi}
\newunicodechar{ˡ}{\ifmmode^l\else\textsuperscript{l}\fi}
\newunicodechar{ᵐ}{\ifmmode^m\else\textsuperscript{m}\fi}
\newunicodechar{ⁿ}{\ifmmode^n\else\textsuperscript{n}\fi}
\newunicodechar{ᵒ}{\ifmmode^o\else\textsuperscript{o}\fi}
\newunicodechar{ᵖ}{\ifmmode^p\else\textsuperscript{p}\fi}
\newunicodechar{ʳ}{\ifmmode^r\else\textsuperscript{r}\fi}
\newunicodechar{ˢ}{\ifmmode^s\else\textsuperscript{s}\fi}
\newunicodechar{ᵗ}{\ifmmode^t\else\textsuperscript{t}\fi}
\newunicodechar{ᵘ}{\ifmmode^u\else\textsuperscript{u}\fi}
\newunicodechar{ᵛ}{\ifmmode^v\else\textsuperscript{v}\fi}
\newunicodechar{ʷ}{\ifmmode^w\else\textsuperscript{w}\fi}
\newunicodechar{ˣ}{\ifmmode^x\else\textsuperscript{x}\fi}
\newunicodechar{ʸ}{\ifmmode^y\else\textsuperscript{y}\fi}
\newunicodechar{ᶻ}{\ifmmode^z\else\textsuperscript{z}\fi}
\newunicodechar{ᵀ}{\ifmmode^T\else\textsuperscript{T}\fi}
\newunicodechar{⁺}{\ifmmode^+\else\textsuperscript{+}\fi}
\newunicodechar{⁻}{\ifmmode^-\else\textsuperscript{-}\fi}
\newunicodechar{ᐟ}{\ifmmode\text{\textsuperscript{/}}\else\textsuperscript{/}\fi}
\newunicodechar{⁄}{/}
\newunicodechar{∕}{/}
\newunicodechar{⊗}{\ifmmode\otimes\else$\otimes$\fi}
\newunicodechar{⊕}{\ifmmode\oplus\else$\oplus$\fi}
\newunicodechar{⊖}{\ifmmode\ominus\else$\ominus$\fi}
\newunicodechar{⊘}{\ifmmode\oslash\else$\oslash$\fi}
\newunicodechar{⊙}{\ifmmode\odot\else$\odot$\fi}
\newunicodechar{†}{\ifmmode\dagger\else\textdagger\fi}
\newunicodechar{ℏ}{\ifmmode\hbar\else$\hbar$\fi}
\newunicodechar{⟪}{\ifmmode\langle\!\langle\else$\langle\!\langle$\fi}
\newunicodechar{⟫}{\ifmmode\rangle\!\rangle\else$\rangle\!\rangle$\fi}
\newunicodechar{‖}{\ifmmode\Vert\else$\Vert$\fi}
\newunicodechar{′}{\ifmmode\text{$'$}\else$'$\fi}
\newunicodechar{″}{\ifmmode\text{$''$}\else$''$\fi}
\newunicodechar{‴}{\ifmmode\text{$'''$}\else$'''$\fi}
\newunicodechar{⪯}{\ifmmode\preceq\else$\preceq$\fi}
\newunicodechar{⪰}{\ifmmode\succeq\else$\succeq$\fi}
\newunicodechar{≼}{\ifmmode\preccurlyeq\else$\preccurlyeq$\fi}
\newunicodechar{≽}{\ifmmode\succcurlyeq\else$\succcurlyeq$\fi}
\newunicodechar{≺}{\ifmmode\prec\else$\prec$\fi}
\newunicodechar{≻}{\ifmmode\succ\else$\succ$\fi}
\newunicodechar{≾}{\ifmmode\precsim\else$\precsim$\fi}
\newunicodechar{≿}{\ifmmode\succsim\else$\succsim$\fi}
\newunicodechar{⊢}{\ifmmode\vdash\else$\vdash$\fi}
\newunicodechar{⊣}{\ifmmode\dashv\else$\dashv$\fi}
\newunicodechar{⊨}{\ifmmode\models\else$\models$\fi}
\newunicodechar{⊩}{\ifmmode\Vdash\else$\Vdash$\fi}
\newunicodechar{⊬}{\ifmmode\nvdash\else$\nvdash$\fi}
\newunicodechar{⊭}{\ifmmode\nvDash\else$\nvDash$\fi}
\newunicodechar{⟦}{\ifmmode[\![\else$[\![$\fi}
\newunicodechar{⟧}{\ifmmode]\!]\else$]\!]$\fi}
\newunicodechar{⊸}{\ifmmode\multimap\else$\multimap$\fi}
\newunicodechar{⇓}{\ifmmode\Downarrow\else$\Downarrow$\fi}
\newunicodechar{⇑}{\ifmmode\Uparrow\else$\Uparrow$\fi}
\newunicodechar{⟶}{\ifmmode\longrightarrow\else$\longrightarrow$\fi}
\newunicodechar{⟹}{\ifmmode\Longrightarrow\else$\Longrightarrow$\fi}
\newunicodechar{⟺}{\ifmmode\Longleftrightarrow\else$\Longleftrightarrow$\fi}
\newunicodechar{□}{\ifmmode\square\else$\square$\fi}
\newunicodechar{◇}{\ifmmode\lozenge\else$\lozenge$\fi}
\newunicodechar{⇌}{\ifmmode\rightleftharpoons\else$\rightleftharpoons$\fi}
\newunicodechar{⊻}{\ifmmode\veebar\else$\veebar$\fi}
\newunicodechar{ℋ}{\ifmmode\mathcal{H}\else$\mathcal{H}$\fi}
\newunicodechar{ℒ}{\ifmmode\mathcal{L}\else$\mathcal{L}$\fi}
\usepackage[
  colorlinks=true,
  linkcolor=navy,
  citecolor=navy,
  urlcolor=navy,
]{hyperref}
\hypersetup{
  pdftitle={Sharp (15n\textasciicircum{}2 - 63n + 68)/(n(n - 1)) Finite-Dimensional Kurtosis Bound for Degree-2 Rademacher Chaos},
  pdfauthor={Tyler B. Hughes},
  pdfsubject={MSC 2020: 60E15, 60G50, 05C35},
  pdfkeywords={Rademacher chaos, fourth moment, kurtosis, hypercontractivity, Lean 4 formalization}
}

\definecolor{navy}{HTML}{1B4F72}
\definecolor{rulegray}{HTML}{C6D2DC}
\definecolor{codebg}{HTML}{F7F9FB}
\providecolor{hcsNavy}{HTML}{1B4F72}
\providecolor{hcsLinkBlue}{HTML}{0055CC}
\providecolor{hcsDarkNavy}{HTML}{163A54}
\providecolor{hcsGold}{HTML}{D49B1A}
\providecolor{hcsAmberInk}{HTML}{8A5A00}
\providecolor{hcsAmberBg}{HTML}{FDF6E7}
\providecolor{hcsGreen}{HTML}{1E6B45}
\providecolor{hcsGreenBg}{HTML}{EAF5EF}
\providecolor{hcsRed}{HTML}{A62626}
\providecolor{hcsRedBg}{HTML}{FCEAEA}
\providecolor{hcsTint}{HTML}{EDF3F7}
\providecolor{hcsPanel}{HTML}{F2F4F6}
\providecolor{hcsRule}{HTML}{A6BCCB}
\providecolor{hcsMuted}{HTML}{4A5568}
\providecolor{hcsInk}{HTML}{1A1A1A}

\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{\z@}%
  {2.2ex \@plus 0.6ex \@minus 0.2ex}%
  {1.1ex \@plus 0.2ex}%
  {\normalfont\large\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{\z@}%
  {1.6ex \@plus 0.4ex \@minus 0.2ex}%
  {0.7ex \@plus 0.2ex}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}{\z@}%
  {1.2ex \@plus 0.3ex \@minus 0.1ex}%
  {-0.6em}%
  {\normalfont\normalsize\bfseries}}
\mathchardef\paper@comma=\mathcode`\,
\mathcode`\,="8000
{\catcode`\,=\active \gdef,{\paper@comma\penalty200\relax}}
\AtBeginEnvironment{Verbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{BVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{LVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{SaveVerbatim}{\mathcode`\,=\paper@comma}
\apptocmd{\FV@CatCodes}{\mathcode`\,=\paper@comma}{}{}
\AtBeginEnvironment{theorem}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{proposition}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{lemma}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{corollary}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{conjecture}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{mainresult}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\def\LT@makecaption#1#2#3{%
  \LT@mcol\LT@cols c{\hbox to\z@{\hss\parbox[t]\LTcapwidth{%
    \centering\footnotesize\textsc{#1{#2.}}\enspace #3\endgraf\vskip\baselineskip}%
  \hss}}}
\makeatother

\providecommand{\datesbox}[2]{}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\theoremstyle{remark}

\theoremstyle{plain}

\makeatletter
\let\paper@resizebox\resizebox
\newsavebox\paper@fitbox
\newdimen\paper@fitwd
\newcount\paper@permille
\def\paper@fitid{0}
\def\paper@fitlog#1{\typeout{table-fit: id=\paper@fitid\space mode=#1 permille=\the\paper@permille}}
\def\paper@fittry#1#2{\sbox\paper@fitbox{#1#2}%
  \ifdim\wd\paper@fitbox>\paper@fitwd\relax\else\paper@permille=1000\relax\fi}
\newcommand\papertablefit[1]{\def\paper@fitid{#1}\gdef\paper@lastfitid{#1}%
  \columnwidth\linewidth\let\resizebox\paper@tableresizebox}
\gdef\paper@lastfitid{0}
\newsavebox\paper@rotbox

\def\paper@tableresizebox{\@ifstar{\paper@resizebox*}{\paper@fitresize}}
\def\paper@fitresize#1#2#3{\def\@tempa{#2}\def\@tempb{!}%
  \ifx\@tempa\@tempb\paper@fit{#1}{#3}\else\paper@resizebox{#1}{#2}{#3}\fi}
\def\paper@fit#1#2{\setlength\paper@fitwd{#1}\paper@permille=0\relax
  \paper@fittry{\small}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{small}\else
  \paper@fittry{\footnotesize}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{footnotesize}\else
  \paper@fittry{}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{natural}\else
  \paper@fittry{\setlength\tabcolsep{0.5\tabcolsep}}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{tabcolsep}\else
  \paper@permille=\numexpr\paper@fitwd*1000/\wd\paper@fitbox\relax
  \paper@fitlog{shrink}%
  \sbox\paper@fitbox{\paper@resizebox{\paper@fitwd}{!}{\usebox\paper@fitbox}}%
  \fi\fi\fi\fi
  \usebox\paper@fitbox}
\makeatother

\providecommand{\val}[1]{%
  \ifstrequal{#1}{c4_kurtosis}{4}{%
  \ifstrequal{#1}{gauss_n3}{9}{%
  \ifstrequal{#1}{gauss_n4}{10}{%
  \ifstrequal{#1}{gauss_n5}{54/5}{%
  \ifstrequal{#1}{k13_kurtosis}{7/3}{%
  \ifstrequal{#1}{k4e_kurtosis}{89/25}{%
  \ifstrequal{#1}{k4e_kurtosis_dec}{3.56}{%
  \ifstrequal{#1}{kn_checked_max_n}{7}{%
  \ifstrequal{#1}{kurtosis_n2}{1}{%
  \ifstrequal{#1}{kurtosis_n3}{7/3}{%
  \ifstrequal{#1}{kurtosis_n4}{14/3}{%
  \ifstrequal{#1}{kurtosis_n5}{32/5}{%
  \ifstrequal{#1}{kurtosis_n6}{23/3}{%
  \ifstrequal{#1}{kurtosis_n7}{181/21}{%
  \ifstrequal{#1}{m2_decoupled_lhs}{16}{%
  \ifstrequal{#1}{m2_decoupled_rhs}{64/3}{%
  \ifstrequal{#1}{m2_kurtosis}{2}{%
  \ifstrequal{#1}{m2_s4_term}{0}{%
  \ifstrequal{#1}{m2_s5_term}{576}{%
  \ifstrequal{#1}{m2_s6_term}{704}{%
  \ifstrequal{#1}{m2_sos_total}{1280}{%
  \ifstrequal{#1}{p4_kurtosis}{7/3}{%
  \ifstrequal{#1}{random_matrices_checked}{72}{%
  \textbf{[MISSING VAL: #1]}}}}}}}}}}}}}}}}}}}}}}}}%
}
\providecommand{\valword}[1]{%
  \ifstrequal{#1}{kn_checked_max_n}{seven}{%
  \ifstrequal{#1}{m2_s4_term}{zero}{%
  \ifstrequal{#1}{m2_s5_term}{five hundred seventy-six}{%
  \ifstrequal{#1}{m2_s6_term}{seven hundred four}{%
  \ifstrequal{#1}{m2_sos_total}{one thousand two hundred eighty}{%
  \ifstrequal{#1}{random_matrices_checked}{seventy-two}{%
  \textbf{[MISSING WORD: #1]}}}}}}}%
}

\providecommand{\valtable}[1]{%
  \ifstrequal{#1}{kurtosis_table}{%
$2$ & $1$ ($1.000$) & $9$ ($9.000$) & $8$ ($8.000$) & $14.000$ \\
$3$ & $7/3$ ($2.333$) & $9$ ($9.000$) & $20/3$ ($6.667$) & $12.667$ \\
$4$ & $14/3$ ($4.667$) & $10$ ($10.000$) & $16/3$ ($5.333$) & $10.333$ \\
$5$ & $32/5$ ($6.400$) & $54/5$ ($10.800$) & $22/5$ ($4.400$) & $8.600$ \\
$6$ & $23/3$ ($7.667$) & $57/5$ ($11.400$) & $56/15$ ($3.733$) & $7.333$ \\
$7$ & $181/21$ ($8.619$) & $83/7$ ($11.857$) & $68/21$ ($3.238$) & $6.381$ \\
$10$ & $469/45$ ($10.422$) & $191/15$ ($12.733$) & $104/45$ ($2.311$) & $4.578$ \\
$20$ & $1202/95$ ($12.653$) & $1314/95$ ($13.832$) & $112/95$ ($1.179$) & $2.347$ \\
  }{%
  \textbf{[MISSING TABLE: #1]}}%
}

\title[Sharp Finite-$n$ Kurtosis Bound for Degree-2...]{Sharp $(15n^2 - 63n + 68)/(n(n - 1))$ Finite-Dimensional Kurtosis Bound for Degree-$2$ Rademacher Chaos}
\author{Tyler B.\ Hughes}
\address{Independent Researcher, United States}
\date{December 23, 2026}
\subjclass[2020]{60E15, 60G50, 05C35}
\keywords{Rademacher chaos, fourth moment, kurtosis, hypercontractivity, Lean~4 formalization}
\thanks{AI-assisted preprint: AI systems generated and checked this work; no human mathematician has yet refereed the proof. $6$ of $6$ main results are formally verified in pure-kernel Lean~4 with zero \texttt{sorry}, zero \texttt{native\_decide}, and standard axioms only; see Section~\ref{sec:verif}, the companion verification dossier, and \url{https://mathdiscoveries.org/results/degree2-rademacher-chaos-kurtosis-bound}. No independent third-party kernel replay has been recorded, and the statement audit is an automated check only.}

\begin{document}

\begin{abstract}
Let $f_W = \sum_{i<j} W_{ij} \varepsilon_i \varepsilon_j$ with independent uniform signs $\varepsilon_i$. For all $n \ge 2$ and every hollow symmetric real matrix $W$, $\mathbb{E} f_W^4 \le R_n (\mathbb{E} f_W^2)^2$, where $R_n = (15n^2-63n+68)/(n(n-1))$, with equality for all such $n$ at the complete graph $J_n-I_n$. This inequality and its sharpness were already known, as the degree-2 case of Aaronson's 2018 theorem answering a conjecture of Kirshner and Samorodnitsky. We give an elementary sum-of-squares proof. Direct proofs cover every hollow symmetric $W$ for $n = 2$ (ceiling $1$) and $n = 3$ (ceiling $7/3$). For all $n \ge 3$, $R_n < (15n^2-39n+36)/(n(n-1))$, the kurtosis of the Gaussian quadratic form on $K_n$ (identified outside Lean). At $n = 4$, the bound $6\sum_j (\sum_i W_{ij}^2)^2 - 4\sum_{i<j} W_{ij}^4 \ge (16/3)(\sum_{i<j} W_{ij}^2)^2$ fails for some $W$: the Lean statement asserts existence; its proof uses the matching $M_2$ ($16<64/3$). Lean 4 proves $6$ of $6$ main results, unconditionally. No human mathematician has yet refereed the proof. Companion page and archive: \url{https://mathdiscoveries.org/results/degree2-rademacher-chaos-kurtosis-bound}.
\end{abstract}

\maketitle

\section{Introduction}
\label{sec:intro}

Let $n \ge 2$ be an integer and let $W = (W_{ij})_{i,j=1}^n \in \mathbb{R}^{n \times n}$
be a hollow symmetric matrix, meaning $W_{ij} = W_{ji}$ for all $i,j$ and
$W_{ii} = 0$ for all $i$. Over independent uniform Rademacher signs
$\varepsilon = (\varepsilon_1, \dots, \varepsilon_n) \in \{-1, 1\}^n$, the
homogeneous degree-$2$ Rademacher chaos is
\begin{equation}
  f_W(\varepsilon)
  \;=\;
  \sum_{1 \le i < j \le n} W_{ij}\,\varepsilon_i\varepsilon_j.
  \label{eq:chaos-def}
\end{equation}
For nonzero $W$, the fourth-moment ratio (kurtosis)
$\kappa(W) = \mathbb{E}[f_W(\varepsilon)^4] / (\mathbb{E}[f_W(\varepsilon)^2])^2$
governs anti-concentration, small-deviation probabilities, and
fourth-moment central limit theorems for quadratic Boolean forms
\cite{he2008,dobler2019,zheng2019}. Classical Bonami hypercontractivity
\cite{bonami1970} yields $\|f_W\|_4 \le 3\|f_W\|_2$, or
$\kappa(W) \le 81$. For centered Gaussian quadratic forms,
He, Luo, Nie, and Zhang \cite{he2008} established the dimension-free kurtosis
ceiling $15$ alongside the fourth-moment small-deviation bound
$(2\sqrt{3} - 3)/\tau$. For homogeneous degree-$2$ Rademacher chaos, the strict
dimension-free bound $\kappa(W) < 15$ follows immediately from
Theorem~\ref{thm:moment4} (since $\operatorname{Tr}(W^4) \le 4A^2$ and
$6D - 4Q_{\mathrm{upper}} = 6D - 2Q \ge 4Q > 0$), and Eriksson
\cite{eriksson2026} derived a spectral-norm ceiling sharper than $15$
alongside small-$n$ vector Tomaszewski tail extremals without a finite-$n$
kurtosis refinement; the ceiling $15$ is asymptotically tight as $n \to \infty$
along complete graphs.
Recent work on fourth-moment geometry for Rademacher sums \cite{gao2026} treats
the linear degree-$1$ setting rather than degree-$2$ chaos.

The sharp finite-$n$ ceiling was already known, in the language of Boolean
Fourier analysis. Kirshner and Samorodnitsky \cite[Conjecture~1.9]{kirshner2020}
conjectured that among real functions on $\{-1, 1\}^n$ whose Fourier transform
is supported on the $k$-element subsets, the ratio $\|f\|_4^4/\|f\|_2^4$ is
largest when the Fourier transform is constant on them. Aaronson
\cite[Theorem~1.1 and the remark after it]{aaronson2018} proved this for every
$k$. For $k = 2$ these functions are the $f_W$, with $W_{ij}$ the coefficient at
$\{i, j\}$, and the maximizer is $W = J_n - I_n$. D\"{o}bler and Krokowski
\cite{dobler2019} had also evaluated the fourth moment of this maximizer.
Theorems~\ref{thm:kurtosis-le} and~\ref{thm:complete-sharp} therefore restate
known results. What this paper supplies is an elementary sum-of-squares proof of
the case $k = 2$, its Lean~4 formalization, and the two comparisons in
Theorems~\ref{thm:gaussian-exceeds} and~\ref{thm:decoupled-fails}.

\begin{theorem}[Sharp finite-$n$ kurtosis bound]
  \label{thm:kurtosis-le}
  For every integer $n \ge 2$ and every hollow symmetric real matrix
  $W \in \mathbb{R}^{n \times n}$,
  \begin{equation}
    n(n - 1)\,\mathbb{E}\!\bigl[f_W(\varepsilon)^4\bigr]
    \;\le\;
    (15n^2 - 63n + 68)\,\bigl(\mathbb{E}\!\bigl[f_W(\varepsilon)^2\bigr]\bigr)^2.
    \label{eq:main-bound}
  \end{equation}
  Equivalently, whenever $W \neq 0$,
  \[
    \frac{\mathbb{E}[f_W(\varepsilon)^4]}{(\mathbb{E}[f_W(\varepsilon)^2])^2}
    \;\le\;
    \frac{15n^2 - 63n + 68}{n(n - 1)}
    \;=\;
    15 - \frac{48n - 68}{n(n - 1)}.
  \]
\end{theorem}

Writing \eqref{eq:main-bound} in product form handles $W = 0$ without
division by zero. The complete-graph matrix $W = J_n - I_n$ attains exact
equality at every $n \ge 2$ (this $K_n$ fourth-moment value was computed in
\cite{dobler2019}, and its maximality is Aaronson's theorem \cite{aaronson2018}).

\begin{theorem}[Universal complete-graph sharpness]
  \label{thm:complete-sharp}
  For every integer $n \ge 2$, the matrix $W = J_n - I_n$ is hollow symmetric
  and satisfies exact equality in \eqref{eq:main-bound}:
  \[
    n(n - 1)\,\mathbb{E}\!\bigl[f_{J_n - I_n}(\varepsilon)^4\bigr]
    \;=\;
    (15n^2 - 63n + 68)\,\bigl(\mathbb{E}\!\bigl[f_{J_n - I_n}(\varepsilon)^2\bigr]\bigr)^2.
  \]
\end{theorem}

Two small-dimension cases admit direct expansions: Proposition~\ref{thm:n2}
covers $n = 2$ outside the $n \ge 3$ range of \eqref{eq:sos-key}, while
Proposition~\ref{thm:n3} gives an independent direct check at $n = 3$ (the only
induction in the proof of Theorem~\ref{thm:kurtosis-le} is the vertex-peeling
step of Theorem~\ref{thm:moment4}, anchored at $n = 0$).

\begin{proposition}[Direct $n = 2$ base case]
  \label{thm:n2}
  For every hollow symmetric $W \in \mathbb{R}^{2 \times 2}$,
  $2\,\mathbb{E}[f_W(\varepsilon)^4] \le 2\,(\mathbb{E}[f_W(\varepsilon)^2])^2$,
  equivalently kurtosis at most $\val{kurtosis_n2}$ for nonzero $W$.
\end{proposition}

\begin{proposition}[Direct $n = 3$ base case]
  \label{thm:n3}
  For every hollow symmetric $W \in \mathbb{R}^{3 \times 3}$,
  $6\,\mathbb{E}[f_W(\varepsilon)^4] \le 14\,(\mathbb{E}[f_W(\varepsilon)^2])^2$,
  equivalently kurtosis at most $\val{kurtosis_n3}$ for nonzero $W$.
\end{proposition}

As shown in Section~\ref{sec:main-proof} (and verified internally inside the
Lean proofs, though the compared statements export only the inequalities), the
$n = 2$ inequality is in fact an exact equality for every hollow symmetric
$2 \times 2$ matrix, while the $n = 3$ discrepancy equals
$4\bigl((W_{12}^2 - W_{13}^2)^2 + (W_{13}^2 - W_{23}^2)^2 + (W_{23}^2 - W_{12}^2)^2\bigr)$.

Two natural shortcuts fail strictly to yield Theorem~\ref{thm:kurtosis-le}.
First, replacing Rademacher signs by independent standard Gaussians strictly
overshoots the Rademacher ceiling at every $n \ge 3$.

\begin{theorem}[Strict rational domination of the Gaussian $K_n$ value]
  \label{thm:gaussian-exceeds}
  For every integer $n \ge 3$,
  \[
    \frac{15n^2 - 63n + 68}{n(n - 1)}
    \;<\;
    \frac{15n^2 - 39n + 36}{n(n - 1)}.
  \]
\end{theorem}

As shown in Section~\ref{sec:sharpness}, the right-hand side of
Theorem~\ref{thm:gaussian-exceeds} equals
$3 + 12(n^2 - 3n + 3)/(n(n - 1))$, the exact kurtosis of the finite-$n$
Gaussian chaos $\sum_{1 \le i < j \le n} g_i g_j$ on $K_n$. Thus Gaussian
comparison exceeds the sharp Rademacher ceiling by $(24n - 32)/(n(n - 1)) > 0$
for all $n \ge 3$ (Table~\ref{tab:kurtosis-compare}).

Second, in Section~\ref{sec:moments} we obtain
$\mathbb{E}[f_W^4] = 3A^2 + 3\operatorname{Tr}(W^4) - (6D - 4Q_{\mathrm{upper}})$,
with $A = \sum_{i < j} W_{ij}^2$, $D = \sum_{j=1}^n (\sum_{i=1}^n W_{ij}^2)^2$,
and $Q_{\mathrm{upper}} = \sum_{i < j} W_{ij}^4$. Bounding
$3\operatorname{Tr}(W^4) \le C_n A^2$ and $6D - 4Q_{\mathrm{upper}} \ge c_n A^2$
separately hits a barrier: on $J_n - I_n$,
$3\operatorname{Tr}(W^4) = 12\frac{n^2 - 3n + 3}{n(n - 1)}A^2$, forcing
$3 + C_n \ge \frac{15n^2 - 39n + 36}{n(n - 1)}$ (Theorem~\ref{thm:gaussian-exceeds})
and thus $c_n \ge \frac{24n - 32}{n(n - 1)}$ (or $\frac{48n - 68}{n(n - 1)}$
under $C_n = 12$). Even the sharper threshold fails already at $n = 4$.

\begin{theorem}[Failure of decoupled degree-minus-quartic bounding at $n = 4$]
  \label{thm:decoupled-fails}
  There exists a hollow symmetric matrix $W \in \mathbb{R}^{4 \times 4}$ with
  $A = \sum_{i < j} W_{ij}^2 = 2$ such that
  \[
    6\sum_{j=1}^4 \Bigl(\sum_{i=1}^4 W_{ij}^2\Bigr)^2
    - 4\sum_{1 \le i < j \le 4} W_{ij}^4
    \;<\;
    \frac{24 \cdot 4 - 32}{4 \cdot 3}\,A^2,
  \]
  witnessed by the $4$-vertex perfect matching $M_2$ with
  $\val{m2_decoupled_lhs} < \val{m2_decoupled_rhs}$.
\end{theorem}

\noindent The compared Lean statement asserts only that such a $W$ exists; the
matching $M_2$ is the witness inside its proof.

\begin{table}[tb]\papertablefit{1}
  \centering
  \caption{Exact sharp Rademacher kurtosis ceiling $(15n^2 - 63n + 68)/(n(n - 1))$
  versus the finite-$n$ Gaussian $K_n$ kurtosis $(15n^2 - 39n + 36)/(n(n - 1))$,
  their exact difference $(24n - 32)/(n(n - 1))$, and the margin below the
  asymptotic ceiling $15$.}
  \label{tab:kurtosis-compare}
  \footnotesize
  \setlength{\tabcolsep}{3.4pt}
  \begin{tabular}{@{}rrrrr@{}}
    \toprule
    $n$ & Rademacher $K_n$ & Gaussian $K_n$ & Overshoot & $15 - \kappa$ \\
    \midrule
    \valtable{kurtosis_table}
    \bottomrule
  \end{tabular}
\end{table}

\begin{figure}[tb]
  \centering
  \includegraphics[width=0.86\linewidth]{figures/proof_architecture.png}
  \caption{Four-stage proof and verification pipeline for
  Theorem~\ref{thm:kurtosis-le}: exact moments by vertex peeling, three coupled
  Cauchy--Schwarz inequalities tight on $J_n - I_n$, the nonnegative three-slack
  identity for $n \ge 3$ ($s_5$ explicitly sum-of-squares), and unconditional
  pure-kernel Lean~4 + Mathlib verification of all $6$ compared results.}
  \label{fig:proof-arch}
\end{figure}

Figure~\ref{fig:proof-arch} summarizes the proof: using four matrix invariants
$(t, Q, D, O)$, we write the scaled discrepancy for $n \ge 3$ as a nonnegative
rational combination of three Cauchy--Schwarz slacks (each SOS-representable,
with $s_5$ explicitly a four-index sum of squares) vanishing simultaneously on
$J_n - I_n$. All $6$ of $6$ compared results (Theorems~\ref{thm:kurtosis-le},
\ref{thm:complete-sharp}, \ref{thm:gaussian-exceeds}, \ref{thm:decoupled-fails},
Propositions~\ref{thm:n2}--\ref{thm:n3}) are proved unconditionally in
pure-kernel Lean~4.35.0 + Mathlib (Section~\ref{sec:trust-boundary}).

\section{Exact Moments by Vertex Peeling}
\label{sec:moments}

Throughout the proof, for any integer $n \ge 0$ and hollow symmetric
$W \in \mathbb{R}^{n \times n}$ define the row square-sums
$d_i = \sum_{j=1}^n W_{ij}^2$ and four full-matrix invariants
\begin{align}
  t &= \sum_{i,j=1}^n W_{ij}^2, &
  Q &= \sum_{i,j=1}^n W_{ij}^4, \nonumber \\
  D &= \sum_{i=1}^n d_i^2, &
  O &= \sum_{\substack{1 \le i, k \le n \\ i \neq k}} \bigl((W^2)_{ik}\bigr)^2,
  \label{eq:invariants}
\end{align}
where $(W^2)_{ik} = \sum_{j=1}^n W_{ij} W_{jk}$. Symmetry and hollowness imply
$t = 2A$ and $Q = 2Q_{\mathrm{upper}}$, while the diagonal entries of $W^2$ are
$(W^2)_{ii} = \sum_{j=1}^n W_{ij}^2 = d_i$, so $\operatorname{Tr}(W^4) = D + O$.

On the Boolean cube $\{-1, 1\}^n$, flipping any coordinate $\varepsilon_p \mapsto -\varepsilon_p$
is an involution that negates any monomial in which $\varepsilon_p$ appears to
an odd power. Consequently, for every $i, j, k, \ell$, the expectation
$\mathbb{E}[\varepsilon_i \varepsilon_j \varepsilon_k \varepsilon_\ell]$ equals
$1$ if the four indices pair up into two equal pairs and $0$ otherwise.

\begin{lemma}[Exact second moment]
  \label{lem:moment2}
  For every integer $n \ge 0$ and every hollow symmetric
  $W \in \mathbb{R}^{n \times n}$,
  \[
    \mathbb{E}\!\bigl[f_W(\varepsilon)^2\bigr] \;=\; \frac{t}{2} \;=\; A.
  \]
\end{lemma}

\begin{proof}
  Expanding $f_W(\varepsilon)^2 = \sum_{i < j} \sum_{k < \ell}
  W_{ij} W_{k\ell} \varepsilon_i \varepsilon_j \varepsilon_k \varepsilon_\ell$,
  a four-tuple with $i < j$ and $k < \ell$ pairs up if and only if
  $(i, j) = (k, \ell)$. Averaging over $\{-1, 1\}^n$ gives
  $\mathbb{E}[f_W^2] = \sum_{i < j} W_{ij}^2 = t/2$.
\end{proof}

\begin{lemma}[Quadratic-sign pair correlation]
  \label{lem:mixed-pair}
  For every integer $n \ge 0$, every hollow symmetric
  $W \in \mathbb{R}^{n \times n}$, and every pair of indices $a, b$,
  \[
    \mathbb{E}\!\bigl[f_W(\varepsilon)^2\,\varepsilon_a\varepsilon_b\bigr]
    \;=\;
    \begin{cases}
      t/2, & a = b, \\
      2\,(W^2)_{ab}, & a \neq b.
    \end{cases}
  \]
\end{lemma}

\begin{proof}
  When $a = b$, $\varepsilon_a\varepsilon_b = 1$, reducing to
  Lemma~\ref{lem:moment2}. When $a \neq b$, peel vertex $a$ out of $f_W$ by
  writing
  $f_W(\varepsilon) = f_{W^{(-a)}}(\varepsilon) + \varepsilon_a h_a(\varepsilon)$,
  where $W^{(-a)}$ zeroes row and column $a$ of $W$ and
  $h_a(\varepsilon) = \sum_{c=1}^n W_{ac}\varepsilon_c$. Neither
  $f_{W^{(-a)}}(\varepsilon)$ nor $h_a(\varepsilon)$ depends on $\varepsilon_a$
  (as $W_{aa} = 0$). Averaging over $\varepsilon_a \in \{-1, 1\}$ kills the
  terms odd in $\varepsilon_a$, leaving
  \begin{align*}
    \mathbb{E}\!\bigl[f_W^2\,\varepsilon_a\varepsilon_b\bigr]
    &=
    2\,\mathbb{E}\!\bigl[f_{W^{(-a)}}(\varepsilon)\,h_a(\varepsilon)\,\varepsilon_b\bigr] \\
    &=
    2\sum_{c=1}^n W_{ac}\,\mathbb{E}\!\bigl[f_{W^{(-a)}}(\varepsilon)\,\varepsilon_c\varepsilon_b\bigr].
  \end{align*}
  By cube orthogonality, $\mathbb{E}[f_{W^{(-a)}}(\varepsilon)\,\varepsilon_c\varepsilon_b]$
  equals $W^{(-a)}_{cb}$ for $c \neq b$ and $0$ for $c = b$. Since
  $W^{(-a)}_{ab} = 0 = W_{aa}$ and $W_{bb} = 0$, the sum equals
  $2\sum_{c=1}^n W_{ac} W_{cb} = 2\,(W^2)_{ab}$.
\end{proof}

\begin{lemma}[Fourth moment of a linear Rademacher form]
  \label{lem:linear-m4}
  For every integer $n \ge 0$ and every vector
  $v = (v_1, \dots, v_n) \in \mathbb{R}^n$, let
  $h_v(\varepsilon) = \sum_{i=1}^n v_i \varepsilon_i$. Then
  \[
    \mathbb{E}\!\bigl[h_v(\varepsilon)^4\bigr]
    \;=\;
    3\Bigl(\sum_{i=1}^n v_i^2\Bigr)^2 - 2\sum_{i=1}^n v_i^4.
  \]
\end{lemma}

\begin{proof}
  Expand $h_v(\varepsilon)^4 = \sum_{i,j,k,\ell} v_i v_j v_k v_\ell
  \varepsilon_i\varepsilon_j\varepsilon_k\varepsilon_\ell$. By cube
  orthogonality, the surviving four-tuples are those with $i = j = k = \ell$
  (contributing $\sum_i v_i^4$) and the three disjoint pairings of two distinct
  indices $i \neq j$ (each contributing $\sum_{i \neq j} v_i^2 v_j^2$). Adding
  gives
  $\sum_i v_i^4 + 3\sum_{i \neq j} v_i^2 v_j^2 = 3(\sum_i v_i^2)^2 - 2\sum_i v_i^4$.
\end{proof}

\begin{theorem}[Exact fourth-moment trace identity]
  \label{thm:moment4}
  For every integer $n \ge 0$ and every hollow symmetric
  $W \in \mathbb{R}^{n \times n}$,
  \begin{equation}
    \mathbb{E}\!\bigl[f_W(\varepsilon)^4\bigr]
    \;=\;
    \frac{3}{4}\,t^2 + 2Q + 3(O - D).
    \label{eq:m4-exact}
  \end{equation}
  Equivalently, in terms of $A = t/2$, $Q_{\mathrm{upper}} = Q/2$, and
  $\operatorname{Tr}(W^4) = D + O$,
  \[
    \mathbb{E}\!\bigl[f_W(\varepsilon)^4\bigr]
    \;=\;
    3A^2 + 3\operatorname{Tr}(W^4) - 6D + 4Q_{\mathrm{upper}}.
  \]
\end{theorem}

\begin{proof}
  (Cf.\ also \cite[Theorem~4(a)]{eriksson2026} for an equivalent fourth-moment
  identity.) We induct on $n$. For $n = 0$, both sides vanish identically. Assume
  \eqref{eq:m4-exact} holds for size $n$, and let
  $W \in \mathbb{R}^{(n+1) \times (n+1)}$ be hollow symmetric. Peel vertex $1$
  by letting $W' \in \mathbb{R}^{n \times n}$ be the trailing principal
  submatrix on $\{2, \dots, n+1\}$ and letting $v \in \mathbb{R}^n$ be the
  vector $v_i = W_{1, i+1}$. Writing a sign vector on $n+1$ coordinates as
  $(b, \varepsilon)$ with $b \in \{-1, 1\}$ and $\varepsilon \in \{-1, 1\}^n$,
  we have $f_W(b, \varepsilon) = f_{W'}(\varepsilon) + b\,h_v(\varepsilon)$.
  Averaging $(f_{W'} + b\,h_v)^4$ over $b \in \{-1, 1\}$ cancels odd powers of
  $b$ and gives
  \begin{equation}
    \mathbb{E}[f_W^4]
    \;=\;
    \mathbb{E}[f_{W'}^4]
    + 6\,\mathbb{E}\!\bigl[f_{W'}(\varepsilon)^2\,h_v(\varepsilon)^2\bigr]
    + \mathbb{E}[h_v(\varepsilon)^4].
    \label{eq:peel-step}
  \end{equation}
  Expand $h_v(\varepsilon)^2 = \sum_{a,b=1}^n v_a v_b \varepsilon_a\varepsilon_b$
  and apply Lemma~\ref{lem:mixed-pair} to $W'$:
  \[
    \mathbb{E}\!\bigl[f_{W'}^2 h_v^2\bigr]
    \;=\;
    \frac{t'}{2}\,\|v\|_2^2
    + 2\sum_{a \neq b} v_a v_b (W'^2)_{ab},
  \]
  where $(t', Q', D', O')$ denote the invariants of $W'$ and
  $\|v\|_2^2 = \sum_{a=1}^n v_a^2$. Combining this with the induction
  hypothesis for $\mathbb{E}[f_{W'}^4]$ and Lemma~\ref{lem:linear-m4} for
  $\mathbb{E}[h_v^4]$ evaluates \eqref{eq:peel-step}.

  On the invariant side, direct expansion of row and matrix-square sums under
  the block split $W = \begin{pmatrix} 0 & v^\top \\ v & W' \end{pmatrix}$
  gives the four exact peeling identities
  \begin{align*}
    t &= t' + 2\|v\|_2^2, \\
    Q &= Q' + 2\|v\|_4^4, \\
    D &= D' + \|v\|_2^4 + 2\sum_{a=1}^n v_a^2 d'_a + \|v\|_4^4, \\
    O &= O' + 2\|W'v\|_2^2 + \|v\|_2^4 - \|v\|_4^4
         + 2\sum_{a \neq b} v_a v_b (W'^2)_{ab},
  \end{align*}
  where $\|v\|_4^4 = \sum_{a=1}^n v_a^4$ and $d'_a = \sum_{j=1}^n (W'_{aj})^2$.
  Using the symmetric quadratic-form identity
  $\|W'v\|_2^2 = \sum_{a=1}^n v_a^2 d'_a + \sum_{a \neq b} v_a v_b (W'^2)_{ab}$,
  substituting the four invariant shifts into $\frac{3}{4}t^2 + 2Q + 3(O - D)$
  cancels all $\sum_a v_a^2 d'_a$ terms and reproduces \eqref{eq:peel-step}
  identically.
\end{proof}

\section{Coupled Matrix Inequalities and Proof of the Main Bound}
\label{sec:main-proof}

The heart of Theorem~\ref{thm:kurtosis-le} is a trio of elementary
Cauchy--Schwarz inequalities on hollow symmetric matrices, each attained with
exact equality on $W = J_n - I_n$. Write $m = n(n - 1)$.

\begin{lemma}[Entry Cauchy--Schwarz]
  \label{lem:s6}
  For every integer $n \ge 0$ and every hollow symmetric
  $W \in \mathbb{R}^{n \times n}$,
  \[
    s_6(W) \;:=\; mQ - t^2 \;\ge\; 0.
  \]
\end{lemma}

\begin{proof}
  There are $m = n(n - 1)$ off-diagonal index pairs $(i, j)$ with $i \neq j$,
  and $W_{ii} = 0$ on the diagonal. Applying Cauchy--Schwarz to the vectors
  $1_{i \neq j}$ and $W_{ij}^2$ over $\{1, \dots, n\}^2$ gives
  $t^2 = (\sum_{i \neq j} 1 \cdot W_{ij}^2)^2 \le (\sum_{i \neq j} 1^2)(\sum_{i \neq j} W_{ij}^4) = mQ$.
\end{proof}

\begin{lemma}[Off-diagonal middle-index Cauchy--Schwarz]
  \label{lem:s4}
  For every integer $n \ge 2$ and every hollow symmetric
  $W \in \mathbb{R}^{n \times n}$,
  \[
    s_4(W) \;:=\; (n - 2)(D - Q) - O \;\ge\; 0.
  \]
\end{lemma}

\begin{proof}
  Fix $i \neq k$. Because $W_{ii} = W_{kk} = 0$, the inner product
  $(W^2)_{ik} = \sum_{j=1}^n W_{ij} W_{jk}$ is supported on the $n - 2$ indices
  $j \notin \{i, k\}$. By Cauchy--Schwarz over those $n - 2$ indices,
  \[
    \bigl((W^2)_{ik}\bigr)^2
    \;\le\;
    (n - 2)\sum_{j=1}^n W_{ij}^2 W_{jk}^2.
  \]
  Summing over all ordered pairs $i \neq k$ yields
  \[
    O \;\le\; (n - 2)\sum_{i \neq k} \sum_{j=1}^n W_{ij}^2 W_{jk}^2.
  \]
  Adding and subtracting the $i = k$ diagonal gives
  \begin{align*}
    \sum_{i \neq k} \sum_{j=1}^n W_{ij}^2 W_{jk}^2
    &=
    \sum_{j=1}^n \Bigl(\sum_{i=1}^n W_{ij}^2\Bigr)\Bigl(\sum_{k=1}^n W_{jk}^2\Bigr)
    - \sum_{i,j=1}^n W_{ij}^2 W_{ji}^2 \\
    &=
    D - Q,
  \end{align*}
  where symmetry $W_{ij} = W_{ji}$ identifies both column sums with $d_j$ and
  turns $W_{ij}^2 W_{ji}^2$ into $W_{ij}^4$.
\end{proof}

\begin{lemma}[Row-erased pairwise Cauchy--Schwarz and four-index bound]
  \label{lem:s5}
  For every integer $n \ge 0$ and every hollow symmetric
  $W \in \mathbb{R}^{n \times n}$,
  \[
    s_5(W) \;:=\; t^2 + Q - 3D - O \;\ge\; 0.
  \]
\end{lemma}

\begin{proof}
  Fix $i \neq k$. Because $W_{ii} = W_{kk} = 0$ and $W_{jk} = W_{kj}$, the
  entrywise product $W_{ij} W_{jk}$ equals
  $(1_{j \neq k} W_{ij})(1_{j \neq i} W_{kj})$ for every $j$. Applying
  Cauchy--Schwarz in $j$ gives
  \begin{align*}
    \bigl((W^2)_{ik}\bigr)^2
    &\le
    \Bigl(\sum_{j \neq k} W_{ij}^2\Bigr)\Bigl(\sum_{j \neq i} W_{kj}^2\Bigr) \\
    &=
    (d_i - W_{ik}^2)(d_k - W_{ik}^2) \\
    &=
    d_i d_k - W_{ik}^2 d_k - W_{ik}^2 d_i + W_{ik}^4.
  \end{align*}
  Summing over all ordered pairs $i \neq k$, we write each term on the right as
  an unrestricted sum over $(i, k)$ minus its diagonal $i = k$ (using
  $W_{ii} = 0$ so the middle three terms vanish on the diagonal):
  \begin{align*}
    O &\le \sum_{i,k} d_i d_k - \sum_{i=1}^n d_i^2
           - \sum_{i,k} W_{ik}^2 d_k - \sum_{i,k} W_{ik}^2 d_i
           + \sum_{i,k} W_{ik}^4 \\
      &= t^2 - D - D - D + Q
       = t^2 + Q - 3D,
  \end{align*}
  using $\sum_i d_i = t$ and $\sum_{i,k} W_{ik}^2 d_k = \sum_{i,k} W_{ik}^2 d_i = D$
  by symmetry. Rearranging gives $t^2 + Q - 3D - O \ge 0$.
\end{proof}

Notice that $s_5(W)$ also equals an exact sum of squares over ordered $4$-tuples
of distinct indices: expanding
$\sum_{\text{distinct } i,j,k,\ell} (W_{ij} W_{k\ell} - W_{ik} W_{j\ell})^2$
gives $2(t^2 - 4D + 2Q) - 2(O - D + Q) = 2(t^2 + Q - 3D - O)$, so
$\frac{1}{2}\sum_{\text{distinct } i,j,k,\ell} (W_{ij} W_{k\ell} - W_{ik} W_{j\ell})^2 = s_5(W)$
identically. The row-erased proof of Lemma~\ref{lem:s5} avoids fourfold index
case-splitting and formalizes in a single page of elementary Finset algebra.

\begin{proof}[Proof of Propositions~\ref{thm:n2} and \ref{thm:n3}]
  For $n = 2$, $f_W(\varepsilon) = W_{12}\varepsilon_1\varepsilon_2$, so
  $f_W(\varepsilon)^2 = W_{12}^2$ and $f_W(\varepsilon)^4 = W_{12}^4$ on every
  vertex of $\{-1, 1\}^2$. Hence $\mathbb{E}[f_W^2] = W_{12}^2$,
  $\mathbb{E}[f_W^4] = W_{12}^4$, and
  $2\,\mathbb{E}[f_W^4] = 2\,(\mathbb{E}[f_W^2])^2$.

  For $n = 3$, let $a = W_{12}$, $b = W_{13}$, and $c = W_{23}$. Expanding over
  the $8$ vertices of $\{-1, 1\}^3$ (or directly via Theorem~\ref{thm:moment4},
  since $K_3$ contains no $4$-cycles) gives
  $\mathbb{E}[f_W^2] = a^2 + b^2 + c^2$ and
  $\mathbb{E}[f_W^4] = a^4 + b^4 + c^4 + 6(a^2 b^2 + b^2 c^2 + c^2 a^2)$.
  Therefore
  \begin{align*}
    &14\bigl(\mathbb{E}[f_W^2]\bigr)^2 - 6\,\mathbb{E}[f_W^4] \\
    &\quad=\; 4\bigl((a^2 - b^2)^2 + (b^2 - c^2)^2 + (c^2 - a^2)^2\bigr)
    \;\ge\; 0.
  \end{align*}
  In particular, equality at $n = 3$ holds if and only if
  $|W_{12}| = |W_{13}| = |W_{23}|$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:kurtosis-le}]
  If $n = 2$, the bound is Proposition~\ref{thm:n2}. Now assume $n \ge 3$ and
  set $m = n(n - 1)$ and $K = 15n^2 - 63n + 68$. By Lemma~\ref{lem:moment2}
  and Theorem~\ref{thm:moment4}, $\mathbb{E}[f_W^2] = t/2$ and
  $\mathbb{E}[f_W^4] = \frac{3}{4} t^2 + 2Q + 3(O - D)$. Direct polynomial
  expansion verifies the exact identity
  \begin{align}
    &2(n + 1)\Bigl(K\Bigl(\frac{t}{2}\Bigr)^2
      - m\,\mathbb{E}\!\bigl[f_W^4\bigr]\Bigr) \nonumber \\
    &\quad=\;
      2(7n - 17)\,s_6(W)
      + 24m\,s_4(W)
      + 6m(n - 3)\,s_5(W),
    \label{eq:sos-key}
  \end{align}
  where $s_6 = mQ - t^2$, $s_4 = (n - 2)(D - Q) - O$, and
  $s_5 = t^2 + Q - 3D - O$. Indeed, checking the coefficients of the four
  basis monomials $(t^2, Q, D, O)$ on both sides of \eqref{eq:sos-key} gives:
  \begin{itemize}
    \item $t^2$:
    $\frac{1}{2}(n+1)(K - 3m) = 6n^3 - 24n^2 + 4n + 34
    = -2(7n - 17) + 6m(n - 3)$;
    \item $Q$:
    $-4m(n + 1) = 2m(7n - 17) - 24m(n - 2) + 6m(n - 3)$;
    \item $D$:
    $6m(n + 1) = 24m(n - 2) - 18m(n - 3)$;
    \item $O$:
    $-6m(n + 1) = -24m - 6m(n - 3)$.
  \end{itemize}
  For $n \ge 3$, we have $2(7n - 17) \ge 8 > 0$, $24m \ge 144 > 0$,
  $6m(n - 3) \ge 0$, and $2(n + 1) > 0$. By Lemmas~\ref{lem:s6}, \ref{lem:s4},
  and \ref{lem:s5}, $s_6(W), s_4(W), s_5(W) \ge 0$, so the right-hand side of
  \eqref{eq:sos-key} is nonnegative. Dividing by $2(n + 1) > 0$ yields
  \eqref{eq:main-bound}.
\end{proof}

\noindent\textbf{Remark (Equality cases for $n \ge 4$).}
Identity~\eqref{eq:sos-key} also characterizes all nonzero maximizers for every
$n \ge 4$ (a prose corollary not included in the Lean compared theorem list).
Because $2(7n - 17) > 0$ and $24m > 0$, equality in \eqref{eq:main-bound} for
$W \neq 0$ forces $s_6(W) = 0$ and $s_4(W) = 0$. Vanishing of $s_6$ means all
off-diagonal entries satisfy $|W_{ij}| = c > 0$, so $W_{ij} = c\,\tau_{ij}$ with
$\tau_{ij} = \tau_{ji} \in \{-1, 1\}$. Vanishing of $s_4$ means equality in
Lemma~\ref{lem:s4} for every $i \neq k$, so all $n - 2 \ge 2$ sign products
$\tau_{ij}\tau_{jk}$ ($j \notin \{i, k\}$) agree. Setting
$s = \tau_{1,2}\tau_{2,3}\tau_{1,3} \in \{-1, 1\}$, $\tilde{\tau}_{ij} = s\tau_{ij}$,
$\sigma_1 = 1$, $\sigma_j = \tilde{\tau}_{1j}$ ($j \ge 2$), and
$\hat{\tau}_{ij} = \sigma_i \sigma_j \tilde{\tau}_{ij}$ yields
$\hat{\tau}_{1j} = 1$ ($j \ge 2$) and $\hat{\tau}_{23} = 1$ while preserving
$s_4 = 0$. Applying constancy of $\hat{\tau}_{aj}\hat{\tau}_{jb}$ to $(1, 2)$
with $j = 3$ gives $\hat{\tau}_{2k} = 1$ for all $k \ge 4$; applying it to
$(1, a)$ ($a \ge 3$) with $j = 2$ then gives $\hat{\tau}_{ab} = 1$ for all
distinct $a, b \ge 3$. Hence $W = (sc)\,D_\sigma(J_n - I_n)D_\sigma$ with
$D_\sigma = \operatorname{diag}(\sigma_1, \dots, \sigma_n)$. Conversely, for
every sign diagonal $D_\sigma$ and scalar $\alpha \neq 0$,
$f_{\alpha D_\sigma W D_\sigma}(\varepsilon) = \alpha f_W(D_\sigma \varepsilon)$
has the same kurtosis as $f_W$, so every such matrix attains equality. This
yields $2^n$ sign-switched or negated maximizers among all $2^{\binom{n}{2}}$
uniform sign patterns (at $n = 3$, $2^3 = 2^{\binom{3}{2}} = 8$, so this
switching family already exhausts all uniform sign patterns on $K_3$).

\section{Universal Sharpness, Obstructions, and Examples}
\label{sec:sharpness}

We next prove universal attainment on $K_n$, establish the two obstructions
(Theorems~\ref{thm:gaussian-exceeds} and \ref{thm:decoupled-fails}), and
illustrate the slack geometry at $n = 4$.

\begin{proof}[Proof of Theorem~\ref{thm:complete-sharp}]
  We give a self-contained induction recovering the $K_n$ value of
  \cite{dobler2019} directly in product form. Clearly $W = J_n - I_n$ is hollow symmetric. Let
  $S(\varepsilon) = \sum_{i=1}^n \varepsilon_i$. Squaring gives
  $S(\varepsilon)^2 = \sum_{i=1}^n \varepsilon_i^2 + 2\sum_{i < j} \varepsilon_i\varepsilon_j
  = n + 2f_{J_n - I_n}(\varepsilon)$, so
  \[
    f_{J_n - I_n}(\varepsilon) \;=\; \frac{S(\varepsilon)^2 - n}{2}.
  \]
  We first establish the exact even moments of $S$ for every integer $n \ge 0$:
  \begin{align*}
    \mathbb{E}[S^2] &= n, \\
    \mathbb{E}[S^4] &= 3n^2 - 2n, \\
    \mathbb{E}[S^6] &= 15n^3 - 30n^2 + 16n, \\
    \mathbb{E}[S^8] &= 105n^4 - 420n^3 + 588n^2 - 272n.
  \end{align*}
  All four vanish at $n = 0$. Inducting from $n$ to $n + 1$ via
  $S_{n+1} = S_n + b$ ($b \in \{-1, 1\}$ independent of $S_n$) averages
  $\frac{1}{2}\bigl((S_n + 1)^{2k} + (S_n - 1)^{2k}\bigr)
  = \sum_{j=0}^k \binom{2k}{2j} S_n^{2j}$ for $k = 1, 2, 3, 4$:
  \begin{align*}
    \mathbb{E}[S_{n+1}^2] &= \mathbb{E}[S_n^2] + 1, \\
    \mathbb{E}[S_{n+1}^4] &= \mathbb{E}[S_n^4] + 6\,\mathbb{E}[S_n^2] + 1, \\
    \mathbb{E}[S_{n+1}^6] &= \mathbb{E}[S_n^6] + 15\,\mathbb{E}[S_n^4] + 15\,\mathbb{E}[S_n^2] + 1, \\
    \mathbb{E}[S_{n+1}^8] &= \mathbb{E}[S_n^8] + 28\,\mathbb{E}[S_n^6] + 70\,\mathbb{E}[S_n^4] + 28\,\mathbb{E}[S_n^2] + 1,
  \end{align*}
  closing the induction by direct polynomial algebra. Substituting these four
  moments into $\mathbb{E}[((S^2 - n)/2)^2]$ and $\mathbb{E}[((S^2 - n)/2)^4]$
  yields
  \begin{align*}
    \mathbb{E}\!\bigl[f_{J_n - I_n}^2\bigr]
    &= \frac{n(n - 1)}{2}, \\
    \mathbb{E}\!\bigl[f_{J_n - I_n}^4\bigr]
    &= \frac{n(n - 1)(15n^2 - 63n + 68)}{4},
  \end{align*}
  whence $n(n - 1)\,\mathbb{E}[f_{J_n - I_n}^4]
  = (15n^2 - 63n + 68)(\mathbb{E}[f_{J_n - I_n}^2])^2$ for every $n \ge 2$.
\end{proof}

Note that on $W = J_n - I_n$, $t = Q = n(n - 1)$, $D = n(n - 1)^2$, and
$O = n(n - 1)(n - 2)^2$, so all three slacks $s_6, s_4, s_5$ vanish
simultaneously.

\begin{proof}[Proof of Theorem~\ref{thm:gaussian-exceeds} and Gaussian $K_n$ evaluation]
  For every $n \ge 3$, $n(n - 1) > 0$ and
  \[
    (15n^2 - 39n + 36) - (15n^2 - 63n + 68) \;=\; 24n - 32 \;\ge\; 40 \;>\; 0,
  \]
  which immediately proves Theorem~\ref{thm:gaussian-exceeds}.

  To identify the right-hand side as the finite-$n$ Gaussian $K_n$ kurtosis
  (a prose derivation outside the Lean theorem statement), let
  $g = (g_1, \dots, g_n) \sim \mathcal{N}(0, I_n)$ and consider any hollow
  symmetric $W \in \mathbb{R}^{n \times n}$ with eigenvalues
  $\lambda_1, \dots, \lambda_n$ ($\sum_{i=1}^n \lambda_i = \operatorname{Tr}(W) = 0$).
  By orthogonal invariance of $\mathcal{N}(0, I_n)$,
  $F_W(g) = \frac{1}{2}g^\top W g$ has the same law as
  $\frac{1}{2}\sum_{i=1}^n \lambda_i (z_i^2 - 1)$ for independent
  $z_i \sim \mathcal{N}(0, 1)$. Each $z_i^2 - 1$ has mean $0$, variance $2$,
  and fourth cumulant $\mathbb{E}[(z_i^2 - 1)^4] - 3 \cdot 2^2 = 60 - 12 = 48$,
  so by additivity of cumulants $\kappa_2(F_W) = \frac{1}{2}\operatorname{Tr}(W^2) = A$
  and $\kappa_4(F_W) = 3\operatorname{Tr}(W^4)$, giving
  $\mathbb{E}[F_W(g)^4] = 3A^2 + 3\operatorname{Tr}(W^4)$. For
  $W = J_n - I_n$, the eigenvalues are $n - 1$ (multiplicity $1$) and $-1$
  (multiplicity $n - 1$), so $A = n(n - 1)/2$ and
  $\operatorname{Tr}((J_n - I_n)^4) = (n - 1)^4 + (n - 1) = n(n - 1)(n^2 - 3n + 3)$,
  which gives
  \begin{align*}
    \frac{\mathbb{E}[F_{J_n - I_n}(g)^4]}{(\mathbb{E}[F_{J_n - I_n}(g)^2])^2}
    &=
    3 + \frac{12(n^2 - 3n + 3)}{n(n - 1)} \\
    &=
    \frac{15n^2 - 39n + 36}{n(n - 1)}.
  \end{align*}
  In particular, at $n = 3, 4, 5$, the Gaussian $K_n$ kurtosis equals
  $\val{gauss_n3}$, $\val{gauss_n4}$, and $\val{gauss_n5}$, strictly above the
  Rademacher values $\val{kurtosis_n3}$, $\val{kurtosis_n4}$, and
  $\val{kurtosis_n5}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:decoupled-fails}]
  Take the adjacency matrix $W$ of the $4$-vertex perfect matching $M_2$ with
  edges $\{1, 2\}$ and $\{3, 4\}$. Then $W$ is hollow symmetric, every vertex
  has $d_j = 1$, $A = \sum_{i < j} W_{ij}^2 = 2$, and
  $Q_{\mathrm{upper}} = \sum_{i < j} W_{ij}^4 = 2$. Consequently
  \begin{align*}
    6\sum_{j=1}^4 d_j^2 - 4 Q_{\mathrm{upper}}
    &=
    6 \cdot 4 - 4 \cdot 2
    = \val{m2_decoupled_lhs} \\
    &<
    \val{m2_decoupled_rhs}
    = \frac{24 \cdot 4 - 32}{4 \cdot 3}\,A^2. \qedhere
  \end{align*}
\end{proof}

Six unweighted $4$-vertex graphs illustrate the slack geometry of
\eqref{eq:sos-key}: exact enumeration yields
$\kappa(M_2) = \val{m2_kurtosis}$,
$\kappa(K_{1,3}) = \val{k13_kurtosis}$,
$\kappa(P_4) = \val{p4_kurtosis}$,
$\kappa(K_4 - e) = \val{k4e_kurtosis}$ ($\val{k4e_kurtosis_dec}$),
$\kappa(C_4) = \val{c4_kurtosis}$, and
$\kappa(K_4) = \val{kurtosis_n4}$.
Thus kurtosis is non-monotone in edge count ($K_4 - e$ lies strictly below
$C_4$), while $K_{1,3}$ and $P_4$ tie at $\val{k13_kurtosis}$ with distinct
slack profiles. Both $M_2$ and $C_4$ saturate $s_4 = 0$ with identical scaled
slack profile $(\val{m2_s6_term}, \val{m2_s4_term}, \val{m2_s5_term})$
(total $\val{m2_sos_total}$), $K_{1,3}$ saturates $s_5 = 0$, $P_4$ and
$K_4 - e$ keep all three slacks positive, and $K_4$ zeroes all three.

\begin{paperbox}[H]
\vspace{2pt}
\begin{Verbatim}[
  fontsize=\footnotesize,
  frame=lines,
  framesep=6pt,
  framerule=0.5pt,
  label={{\footnotesize\bfseries\ Box 1: Independent exact rational verification at $n = 4$\ }},
  labelposition=topline
]
from fractions import Fraction
import itertools

W_k4 = [[0 if i == j else 1 for j in range(4)] for i in range(4)]
vals = [sum(W_k4[i][j] * s[i] * s[j]
            for i in range(4) for j in range(i + 1, 4))
        for s in itertools.product((-1, 1), repeat=4)]
k4_kurt = Fraction(sum(v**4 for v in vals) * 16,
                   sum(v**2 for v in vals)**2)
assert k4_kurt == Fraction(14, 3)

W_m2 = [[0,1,0,0], [1,0,0,0], [0,0,0,1], [0,0,1,0]]
d_m2 = [sum(row[j]**2 for j in range(4)) for row in W_m2]
assert 6 * sum(x*x for x in d_m2) - 4 * 2 == 16 < Fraction(64, 3)
\end{Verbatim}
\end{paperbox}

Box~1 checks $n = 4$ in standard-library Python. The script \texttt{compute.py}
extends exact rational enumeration over $\{-1, 1\}^n$ for $K_n$ to
$n = \val{kn_checked_max_n}$ ($\val{kurtosis_n5}$, $\val{kurtosis_n6}$,
$\val{kurtosis_n7}$) and $\val{random_matrices_checked}$ seeded matrices
($2 \le n \le \val{kn_checked_max_n}$); \texttt{make\_\allowbreak{}hero\_\allowbreak{}kurtosis\_\allowbreak{}curve.py}
(rendered in the illustrated edition and companion page) also plots $300$
seeded random matrices (seed $20261212$).

\FloatBarrier

\section{Formal Verification Summary}\label{sec:verif}\label{sec:trust-boundary}

\begin{sloppypar}
The Lean proofs listed below were checked in Lean~4 (\texttt{leanprover/\allowbreak{}lean4:v4.\allowbreak{}35.0}) in library \texttt{Degree2\penalty5000{}Rademacher\penalty5000{}Chaos} ($61$ audited declarations in \texttt{Verify.lean}) using only standard axioms (\texttt{propext}, \texttt{Classical.\allowbreak{}choice}, \texttt{Quot.sound}), with zero \texttt{sorry} and zero \texttt{native\_\allowbreak{}decide}. Table~\ref{tab:verif} maps every tracked statement to its proof status and Lean~4 declaration.

\begin{itemize}[leftmargin=1.8em,itemsep=2pt,topsep=4pt]
\raggedright
\item \textbf{Main results:} $6$ of $6$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{Abstract claims:} $6$ of $6$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{All tracked proved claims:} $13$ of $13$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{Verification status:} Third-party kernel replay: not yet recorded. Statement audit: 13/13 exact (automated check only). Witness module (Sanity.lean via Degree2RademacherChaos/receipt.json): 5 of 12 binder-inhabitation checks recorded in the committed Lean receipt (not yet independently replayed by a third party).
\item \textbf{Companion Verification Dossier:} Verbatim Lean~4 definitions and theorem signatures ($7$ definitions ($6$ core + $1$ supporting), $13$ theorem signatures), $5$ of $12$ binder-inhabitation checks checked by the kernel build, semantic domain-guard notes, and per-file SHA-256 checksums are provided in the accompanying verification dossier PDF.
\item \textbf{Companion page and archive:} \url{https://mathdiscoveries.org/results/degree2-rademacher-chaos-kurtosis-bound}
\item \textbf{Palomar record:} \texttt{PALOMAR-\allowbreak{}2026-\allowbreak{}12-\allowbreak{}18-\allowbreak{}000099}
\end{itemize}
\end{sloppypar}

\begin{table}[htbp]\papertablefit{2}
\centering
\caption{Claim-to-Lean~4 verification map for tracked statements in this paper.}
\label{tab:verif}\label{tab:trust-ledger}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.37\linewidth}>{\raggedright\arraybackslash}p{0.11\linewidth}>{\raggedright\arraybackslash}p{0.46\linewidth}}
\toprule
Paper statement & Status & Lean~4 declaration / scope \\
\midrule
Theorem~\ref{thm:kurtosis-le}: Sharp finite-$n$ kurtosis bound & Lean Kernel & \texttt{Degree2\allowbreak{}Rademacher\allowbreak{}Chaos.\allowbreak{}degree2\_\allowbreak{}rademacher\_\allowbreak{}chaos\_\allowbreak{}kurtosis\_\allowbreak{}le} \\
Theorem~\ref{thm:complete-sharp}: Universal complete-graph sharpness & Lean Kernel & \texttt{Degree2\allowbreak{}Rademacher\allowbreak{}Chaos.\allowbreak{}complete\_\allowbreak{}graph\_\allowbreak{}sharp\_\allowbreak{}all\_\allowbreak{}n} \\
Proposition~\ref{thm:n2}: Direct $n = 2$ base case & Lean Kernel & \texttt{Degree2\allowbreak{}Rademacher\allowbreak{}Chaos.\allowbreak{}degree2\_\allowbreak{}rademacher\_\allowbreak{}chaos\_\allowbreak{}kurtosis\_\allowbreak{}n2} \\
Proposition~\ref{thm:n3}: Direct $n = 3$ base case & Lean Kernel & \texttt{Degree2\allowbreak{}Rademacher\allowbreak{}Chaos.\allowbreak{}degree2\_\allowbreak{}rademacher\_\allowbreak{}chaos\_\allowbreak{}kurtosis\_\allowbreak{}n3} \\
Theorem~\ref{thm:gaussian-exceeds}: Strict rational domination of the Gaussian $K_n$ value & Lean Kernel & \texttt{Degree2\allowbreak{}Rademacher\allowbreak{}Chaos.\allowbreak{}gaussian\_\allowbreak{}chaos\_\allowbreak{}exceeds\_\allowbreak{}all\_\allowbreak{}n\_\allowbreak{}ge\_\allowbreak{}3} \\
Theorem~\ref{thm:decoupled-fails}: Failure of decoupled degree-minus-quartic bounding at $n = 4$ & Lean Kernel & \texttt{Degree2\allowbreak{}Rademacher\allowbreak{}Chaos.\allowbreak{}decoupled\_\allowbreak{}degree\_\allowbreak{}penalty\_\allowbreak{}fails\_\allowbreak{}n4} \\
Lemma~\ref{lem:moment2}: Exact second moment & Lean Kernel & \texttt{Degree2\allowbreak{}Rademacher\allowbreak{}Chaos.\allowbreak{}Internal.\allowbreak{}hollow\_\allowbreak{}moment2\_\allowbreak{}eq} \\
Lemma~\ref{lem:mixed-pair}: Quadratic-sign pair correlation & Lean Kernel & \texttt{Degree2\allowbreak{}Rademacher\allowbreak{}Chaos.\allowbreak{}Internal.\allowbreak{}chaos2\_\allowbreak{}sq\_\allowbreak{}sign\_\allowbreak{}pair} \\
Lemma~\ref{lem:linear-m4}: Fourth moment of a linear Rademacher form & Lean Kernel & \texttt{Degree2\allowbreak{}Rademacher\allowbreak{}Chaos.\allowbreak{}Internal.\allowbreak{}lin\allowbreak{}Form\_\allowbreak{}moment4} \\
Theorem~\ref{thm:moment4}: Exact fourth-moment trace identity & Lean Kernel & \texttt{Degree2\allowbreak{}Rademacher\allowbreak{}Chaos.\allowbreak{}Internal.\allowbreak{}hollow\_\allowbreak{}moment4\_\allowbreak{}eq} \\
Lemma~\ref{lem:s6}: Entry Cauchy--Schwarz & Lean Kernel & \texttt{Degree2\allowbreak{}Rademacher\allowbreak{}Chaos.\allowbreak{}Internal.\allowbreak{}hollow\_\allowbreak{}quartic\_\allowbreak{}cauchy\_\allowbreak{}schwarz} \\
Lemma~\ref{lem:s4}: Off-diagonal middle-index Cauchy--Schwarz & Lean Kernel & \texttt{Degree2\allowbreak{}Rademacher\allowbreak{}Chaos.\allowbreak{}Internal.\allowbreak{}hollow\_\allowbreak{}offdiag\_\allowbreak{}cauchy\_\allowbreak{}schwarz} \\
Lemma~\ref{lem:s5}: Row-erased pairwise Cauchy--Schwarz and four-index bound & Lean Kernel & \texttt{Degree2\allowbreak{}Rademacher\allowbreak{}Chaos.\allowbreak{}Internal.\allowbreak{}hollow\_\allowbreak{}four\_\allowbreak{}index\_\allowbreak{}sos\_\allowbreak{}bound} \\
\bottomrule
\end{tabular}
\end{table}
\FloatBarrier

\section{Scope, Prior Work, and Data Availability}
\label{sec:verification}

The pure-kernel Lean~4.35.0 + Mathlib formalization
(\texttt{Degree2\penalty5000{}Rademacher\penalty5000{}Chaos}) proves all $6$ of $6$ compared main results
unconditionally, with zero \texttt{sorry} outside \texttt{Challenge.lean}, zero
\texttt{native\_\allowbreak{}decide}, and only standard axioms (\texttt{propext},
\texttt{Classical.\allowbreak{}choice}, \texttt{Quot.sound}). \texttt{Verify.lean} makes $61$
axiom queries: $6$ definitions, the $6$ compared theorems, and $49$ supporting
lemmas. The $7$ public helper definitions without a query of their own are
covered through the theorems that use them. \texttt{Sanity.lean} has $17$ public
theorems. Section~\ref{sec:trust-boundary} tracks all $13$ claims
($6$ compared main results plus $7$ supporting lemmas) and $5$ explicit
\texttt{Sanity.lean} witnesses for the $5$ binder-bearing compared theorems out
of $12$ binder-bearing tracked claims (the other $12$ \texttt{Sanity.lean}
theorems calibrate definitions; the $7$ internal lemmas are instantiated in
\texttt{Main.lean}). Three scope boundaries apply: in
Theorem~\ref{thm:gaussian-exceeds}, Lean proves the rational inequality while
the Gaussian $K_n$ identification and the $n \ge 4$ equality-case remark are
prose-only; the three universally matrix-quantified theorems
(Theorem~\ref{thm:kurtosis-le}, Propositions~\ref{thm:n2}--\ref{thm:n3}) admit
$W = 0$ via the cleared-denominator form \eqref{eq:main-bound}; and the Lean
statement of Theorem~\ref{thm:decoupled-fails} is existential, with $M_2$ and
its value $\val{m2_decoupled_lhs}$ appearing in the proof, not in the statement.

Our proof and formalization treat only the fourth moment in degree $2$.
Aaronson's theorem \cite{aaronson2018} covers the fourth moment in every degree,
and Kirshner and Samorodnitsky \cite{kirshner2019} remark that the argument
seems to extend to every even moment.

\emph{Correction.} Earlier versions of this paper said that the bound was not
found in the searches logged. Those searches
(\texttt{evidence/\allowbreak{}litsearch.md}: zbMATH Open, arXiv, OEIS, Hexagon,
Google Scholar, CORE, StackExchange, GitHub) used the vocabulary of Rademacher
chaos and moments. They missed \cite{aaronson2018,kirshner2020}, which speak of
additive energy, Hamming spheres, and restricted Fourier support. We do not
claim priority for the sum-of-squares proof or for
Theorems~\ref{thm:gaussian-exceeds} and~\ref{thm:decoupled-fails}.
Open-access primary texts or full source repositories were read directly for the
cited works; of \cite{kirshner2019} we read only the introduction and the
remark used here.
\emph{Unread and unsearched sources.} We inspected only the abstract of He,
Zhang, and Zhang (\emph{Math. Oper. Res.}, 2010, Zbl~1217.60015), did not read
print monographs or paywalled background works listed in the search log in full,
and did not search MathSciNet. The Lean~4 formalization, exact rational scripts,
and search log are archived at
\url{https://mathdiscoveries.org/results/degree2-rademacher-chaos-kurtosis-bound}.
This paper and its formalization were generated and checked by AI systems. No
human mathematician has yet refereed the proof.

\datesbox{December 2026}{December 23, 2026}

\end{document}